\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.1in]{geometry}
\usepackage{enumitem}
\usepackage{tikz}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\rev}[1]{\overline{#1}}

\title[Regular $n$-gons can be squared with $n/4+o(n)$ pieces]{Regular $n$-gons can be squared\\ with $n/4+o(n)$ pieces}
\author{Liam Moore}
\date{December 27, 2026}

\begin{document}
\begin{abstract}
Let $s(n)$ and $r(n)$ be the least numbers of polygonal pieces in a dissection of a regular $n$-gon into a square and into a rectangle of any proportions. We prove that $r(n)\le s(n)\le n/4+o(n)$. The best upper bound for all $n$ with a published proof that we know of is $n/2+o(n)$, due to Kranakis, Krizanc and Urrutia. Together with their lower bound $s(n)\ge n/4$ and the author's earlier lower bound $r(n)\ge(n+2)/4$, the result shows that $s(n)/n$ and $r(n)/n$ tend to $1/4$, as conjectured by Theobald. The pieces are moved by orientation-preserving isometries. The cuts are staircases whose steps are parallel to sides of the $n$-gon. They are chosen so that all but a small proportion of the pieces fit together around points where three convex corners meet, which is what equality in the counting argument behind the lower bound requires.
\end{abstract}
\maketitle

\section{Introduction}

A \emph{dissection} of a polygon $P$ into a polygon $Q$ cuts $P$ into finitely many simple polygons, the \emph{pieces}, with disjoint interiors, and moves them by isometries so that they form $Q$, again with disjoint interiors. Let $s(n)$ and $r(n)$ be the least numbers of pieces in a dissection of a regular $n$-gon into a square and into a rectangle of any proportions. Clearly $r(n)\le s(n)$. Sloane and Theobald \cite{ST} give upper bounds for small $n$ and record Theobald's conjecture that $r(n)/n$ and $s(n)/n$ are at least $\frac14$ for $n>10$ and tend to $\frac14$.

\begin{theorem}\label{thm:main}
There is an absolute constant $C$, and for every integer $m\ge2$ a constant $C_m$, such that for all $n\ge3$
\[ s(n)\le \frac n4+\frac{Cn}{m}+C_m. \]
\end{theorem}

\begin{corollary}\label{cor:limit}
$\displaystyle\lim_{n\to\infty}\frac{s(n)}n=\lim_{n\to\infty}\frac{r(n)}n=\frac14$.
\end{corollary}
\begin{proof}
Letting $n\to\infty$ and then $m\to\infty$ in Theorem~\ref{thm:main} gives $\limsup r(n)/n\le\limsup s(n)/n\le\frac14$. For the lower bound, $r(n)\ge(n+2)/4$ for $n\ge5$ by \cite[Corollary~4.6]{Moore}, and $s(n)\ge r(n)$. For squares, the bound $s(n)\ge\lceil n/4\rceil$ is already in \cite[Theorem~3]{KKU}.
\end{proof}

\subsection*{What was known}
Kranakis, Krizanc and Urrutia \cite{KKU} proved $\lceil n/4\rceil\le s(n)\le n/2+o(n)$ for large $n$. Their upper bound uses straight cuts only. In \cite{Moore} the author proved $|n-n'|\le4k-6$ whenever a convex $n$-gon has a $k$-piece dissection into a convex $n'$-gon, and deduced that $r(n)\ge\lceil(n+2)/4\rceil$, which is the lower half of the conjecture for rectangles.

For \emph{even} $n\ge14$, Theobald's website \cite{Th} states the formula
\[ s(n)\le\lfloor n/4\rfloor+2\lfloor\log_3(n/14)\rfloor+6 . \]
The page shows dissections for a number of even $n$ up to $100$ and credits the basic idea to David Paterson, but it contains no written proof. Where that formula holds, it is much stronger than Theorem~\ref{thm:main}, and it already gives the limit $\frac14$ along even $n$. The companion page for odd $n$ \cite{ThOdd} lists dissections for individual odd $n$ up to $29$ and no formula. So the contribution of this paper is a proof, and one that covers odd $n$. The constants $C$ and $C_m$ are large, and the theorem says nothing useful about small $n$.

\subsection*{Idea of the proof}
The starting point is the equality case of the bound in \cite[Lemma~3.6 and Theorem~4.4]{Moore}. For $k$ pieces to absorb nearly $4k$ vertices, nearly all cuts must end at vertices of the $n$-gon (or at reflex corners of pieces), and nearly every point of the target where pieces meet must be a point where three convex corners meet. The first condition is met by a strip that has two consecutive sides of the $n$-gon at one end and copies of two consecutive sides at the other. Such strips account for four sides each, so there are about $n/4$ of them.

The difficulty is the second condition. If the strips are cut by straight lines, copies of the same strip almost tile, but not quite, because the two long sides of a strip have different lengths. We replace the straight cuts by staircases whose rises are unit vectors parallel to sides of the $n$-gon, and use $2m+1$ versions of every strip, which differ in the position of one long step. Then the tops of some versions fit the tops of others exactly, and likewise for the bottoms (Lemma~\ref{lem:exchange}). Only one strip in $O(m)$ is left with an unmatched long side, and this costs $O(n/m)$ additional pieces.

The copies have to be accounted for. At their second ends the strips are cut along a copy of an arc of the boundary, which leaves a hollow in the rest of the polygon. The hollow is filled by a cap cut off at another arc (Lemma~\ref{lem:core}).

\subsection*{Conventions}
$O(\cdot)$ has absolute constants, and $O_m(\cdot)$ has constants depending only on $m$. The \emph{number of sides} of a collection of polygons is the sum of their numbers of sides. ``For large $n$'' means for $n\ge n_0(m)$. We may assume that $n$ is large in this sense. The remaining $n$ are covered by the choice of $C_m$, as $s(n)$ is finite.

\section{The slices}\label{sec:slices}

Scale the $n$-gon $P$ to have side $1$, and put $\beta=2\pi/n$. Its circumradius is about $n/2\pi$. Write $e(x)=(\sin x,-\cos x)$. Fix $m\ge2$, put $\delta=1/(100m^2)$ and $D=\delta n$, let $h=(D/8m,0)$, and let
\[ \textstyle R=\lceil \ell/2D\rceil+10,\qquad N=4m^2R(2m+1), \]
where $\ell=\sqrt{\operatorname{area}P}\approx0.28n$. So $R$ is of order $m^2$ and $N$ of order $m^5$. As $\ell/n$ increases to a limit, neither depends on $n$ once $n$ is large. Let $t=2\lfloor n/2N\rfloor$. 

Let $\theta=0.18$. For $0\le i\le t/2+1$ define unit vectors
\[ a_i=e(-\theta+2i\beta),\quad b_i=e(-\theta+(2i+1)\beta),\quad c_i=e(\theta-2i\beta),\quad d_i=e(\theta-(2i+1)\beta). \]
As $t\beta\le2\pi/N<0.01$, all $a,b$ have angle in $[-0.18,-0.17]$ and all $c,d$ in $[0.17,0.18]$. The left and right vectors are mirror images in a vertical line. This symmetry matters: it makes $R_i-L_i$ \emph{exactly} horizontal for every $i$ below, so all long edges of all pieces stay parallel up to $O(m)$. Let $L_0=0$, $R_0=(D,0)$, $L_i=L_{i-1}+a_i+b_i$, $R_i=R_{i-1}+c_i+d_i$. The \emph{left chain} $L_0L_1\cdots$ and the \emph{right chain} $R_0R_1\cdots$ each consist of $t$ unit edges, consecutive ones turning by $\beta$, so each is congruent to an arc of $\partial P$. Both are convex as seen from the region between them.

\smallskip\noindent\textbf{Words.} We describe a path by the sequence (\emph{word}) of its edge vectors. The reversed word is written $\rev{W}$. Turning a path through $180^\circ$ and reading it backwards gives $\rev W$.

\smallskip\noindent\textbf{Cuts.} For $1\le j\le2m+1$ let $C_i^j$ be the path from $L_i$ to $R_i$ with $2m+1$ \emph{treads} separated by $2m$ \emph{rises}. The rises are alternately $-d_i$ and $-a_{i+1}$, starting with $-d_i$. All treads equal $h$ except the $j$-th, which is
\[ P_i=R_i-L_i+m(d_i+a_{i+1})-2mh . \]
So the end point is correct. The vector $(c_k+d_k)-(a_k+b_k)$ is horizontal, of length less than $0.72$. So $R_i-L_i$ is horizontal, of length between $D$ and $D+0.36t$. Since $R\ge14m^2$ for large $n$, we have $N\ge112m^5$, and so
\begin{equation}\label{eq:t}
0.36\,t\le\frac{0.36\,n}{112m^5}\le\frac{0.33}{m^3}D\le0.045D .
\end{equation}
Hence for large $n$ the horizontal part of $P_i$ is between $0.7D$ and $0.8D$, and its vertical part is between $-2m$ and $0$. The treads $h$ are horizontal, and all treads are longer than $10$ for large $n$. All rises go up, the rises $-d_i$ leaning left and the rises $-a_{i+1}$ leaning right, by angles between $0.17$ and $0.18$.

\begin{lemma}\label{lem:slices}
For fixed $j$ the cuts $C_0^j,\dots,C_{t/2}^j$ are pairwise disjoint, in this order from top to bottom, and with the two chains they bound simple polygons $X_i^j$ ($1\le i\le t/2$) with disjoint interiors. Read clockwise from $L_{i-1}$, the boundary of $X_i^j$ is $C_{i-1}^j$, then $c_i,d_i$, then $C_i^j$ backwards, then $b_i,a_i$ backwards.
\end{lemma}
\begin{proof}
$C_{i-1}^j$ and $C_i^j$ have the same pattern. Let $z\in C_i^j$ and let $z'$ be the corresponding point of $C_{i-1}^j$. Up to $O(m\beta)$, $z'-z$ is a convex combination of $-(a_i+b_i)$ and $-(c_i+d_i)$, so its horizontal part is at most $0.37$ in absolute value and its vertical part is more than $1.9$. Suppose $z\in C_{i-1}^j$ too. Then $C_{i-1}^j$ has two points at horizontal distance at most $0.37$ and vertical distance more than $1.9$. But consecutive rises are more than $9$ apart, so the part of the path between two such points contains at most one rise, and their vertical distance is less than $1.1$. So the cuts are disjoint, and $C_i^j$ is below $C_{i-1}^j$. Near the chains, the cuts are treads with slope $O(m/D)$, and the edges $a_i,b_i$ and $c_i,d_i$ lie between the two treads at their ends. The claims follow.
\end{proof}

\begin{figure}[ht]
\begin{tikzpicture}[scale=0.36,line join=round]
\draw[fill=blue!18] (0.000,0.000) -- (11.004,-1.970) -- (10.829,-0.985) -- (13.829,-0.985) -- (14.000,-0.000) -- (17.000,-0.000) -- (17.171,-0.985) -- (17.338,-1.971) -- (14.338,-1.971) -- (14.175,-2.958) -- (11.175,-2.958) -- (11.342,-3.944) -- (-0.338,-1.971) -- (-0.171,-0.985) -- cycle;
\draw[fill=blue!18] (-0.338,-1.971) -- (11.342,-3.944) -- (11.175,-2.958) -- (14.175,-2.958) -- (14.338,-1.971) -- (17.338,-1.971) -- (17.502,-2.958) -- (17.661,-3.945) -- (14.661,-3.945) -- (14.506,-4.933) -- (11.506,-4.933) -- (11.665,-5.920) -- (-0.661,-3.945) -- (-0.502,-2.958) -- cycle;
\draw[fill=blue!18] (-0.661,-3.945) -- (11.665,-5.920) -- (11.506,-4.933) -- (14.506,-4.933) -- (14.661,-3.945) -- (17.661,-3.945) -- (17.816,-4.933) -- (17.968,-5.921) -- (14.968,-5.921) -- (14.820,-6.910) -- (11.820,-6.910) -- (11.972,-7.899) -- (-0.968,-5.921) -- (-0.816,-4.933) -- cycle;
\node[right] at (18.2,-3.00) {class $1$};
\draw[fill=orange!30] (0.000,-8.000) -- (3.000,-8.000) -- (2.825,-7.015) -- (13.829,-8.985) -- (14.000,-8.000) -- (17.000,-8.000) -- (17.171,-8.985) -- (17.338,-9.971) -- (14.338,-9.971) -- (14.175,-10.958) -- (2.494,-8.985) -- (2.662,-9.971) -- (-0.338,-9.971) -- (-0.171,-8.985) -- cycle;
\draw[fill=orange!30] (-0.338,-9.971) -- (2.662,-9.971) -- (2.494,-8.985) -- (14.175,-10.958) -- (14.338,-9.971) -- (17.338,-9.971) -- (17.502,-10.958) -- (17.661,-11.945) -- (14.661,-11.945) -- (14.506,-12.933) -- (2.180,-10.958) -- (2.339,-11.945) -- (-0.661,-11.945) -- (-0.502,-10.958) -- cycle;
\draw[fill=orange!30] (-0.661,-11.945) -- (2.339,-11.945) -- (2.180,-10.958) -- (14.506,-12.933) -- (14.661,-11.945) -- (17.661,-11.945) -- (17.816,-12.933) -- (17.968,-13.921) -- (14.968,-13.921) -- (14.820,-14.910) -- (1.881,-12.933) -- (2.032,-13.921) -- (-0.968,-13.921) -- (-0.816,-12.933) -- cycle;
\node[right] at (18.2,-11.00) {class $2$};
\draw[fill=green!22] (0.000,-16.000) -- (3.000,-16.000) -- (2.825,-15.015) -- (5.825,-15.015) -- (5.996,-14.030) -- (17.000,-16.000) -- (17.171,-16.985) -- (17.338,-17.971) -- (5.658,-15.999) -- (5.494,-16.985) -- (2.494,-16.985) -- (2.662,-17.971) -- (-0.338,-17.971) -- (-0.171,-16.985) -- cycle;
\draw[fill=green!22] (-0.338,-17.971) -- (2.662,-17.971) -- (2.494,-16.985) -- (5.494,-16.985) -- (5.658,-15.999) -- (17.338,-17.971) -- (17.502,-18.958) -- (17.661,-19.945) -- (5.335,-17.970) -- (5.180,-18.958) -- (2.180,-18.958) -- (2.339,-19.945) -- (-0.661,-19.945) -- (-0.502,-18.958) -- cycle;
\draw[fill=green!22] (-0.661,-19.945) -- (2.339,-19.945) -- (2.180,-18.958) -- (5.180,-18.958) -- (5.335,-17.970) -- (17.661,-19.945) -- (17.816,-20.933) -- (17.968,-21.921) -- (5.028,-19.944) -- (4.881,-20.933) -- (1.881,-20.933) -- (2.032,-21.921) -- (-0.968,-21.921) -- (-0.816,-20.933) -- cycle;
\node[right] at (18.2,-19.00) {class $3$};
\end{tikzpicture}
\caption{Slices $X_1,X_2,X_3$ in each of the three classes for $m=1$ (proportions exaggerated). Each cut has $2m$ unit rises, and the long tread $P_i$ is in position $j$.}
\end{figure}

\section{Reassembling the slices with the same index}

Fix $i$ and write $A=-d_i$, $B=-a_i$, $A^-=-d_{i-1}$, $B^+=-a_{i+1}$. As words,
\begin{align*}
\text{top of }X_i^j:&\quad C_{i-1}^j=\ast A^-\ast B\ast\cdots A^-\ast B\,\ast,\\
\text{bottom of }X_i^j:&\quad C_{i}^j=\ast A\ast B^+\ast\cdots A\ast B^+\ast,
\end{align*}
where the stars are treads.

\begin{lemma}[Exchange]\label{lem:exchange}
\textup{(a)} If $j\le 2m$ and $j'=2m+1-j$, then $C_{i-1}^{j}=UBh$ and $C_{i-1}^{j'}=\rev U B h$ for some word $U$.
\textup{(b)} If $j\ge2$ and $j''=2m+3-j$, then $C_i^j=hAZ$ and $C_i^{j''}=hA\rev Z$ for some word $Z$.
\end{lemma}
\begin{proof}
(a) As $j\ne2m+1$, the last tread is $h$. The rest $U$ has rises $A^-,B,\dots,A^-$, a palindrome, and $2m$ treads with the long one in position $j$. Reversal moves it to position $2m+1-j$. Part (b) is the same with the first tread and first rise removed.
\end{proof}

\noindent\textbf{Rows.} Let $X^j=X_i^j$ and let $\rev X^{j}$ be $X^j$ turned through $180^\circ$. Its top is $\rev{C_i^j}$, its bottom $\rev{C_{i-1}^j}$; its left edges are, downwards, $d_i,c_i$, and its right edges $b_i,a_i$. In a \emph{row} we place $X^{j_1},\rev X^{j_2},X^{j_3},\rev X^{j_4},\dots$ from left to right so that
\begin{itemize}
\item the edge $c_i$ of each $X$ is glued to the edge $c_i$ of the next $\rev X$;
\item the edge $b_i$ of each $\rev X$ is glued to the edge $b_i$ of the next $X$.
\end{itemize}
The edges $d_i,a_i$ become part of the boundaries. So the row is bounded by the curves
\begin{equation}\label{eq:row}
\text{top: }\ C_{i-1}^{j_1}\,A\,\rev{C_i^{j_2}}\,B\,C_{i-1}^{j_3}\,A\cdots,\qquad
\text{bottom: }\ C_{i}^{j_1}\,A\,\rev{C_{i-1}^{j_2}}\,B\,C_{i}^{j_3}\,A\cdots .
\end{equation}

To see that this is a tiling, let $pq$ be a glued edge $c_i$, with $p$ above $q$. The tile $X$ to its left has a top tread ending at $p$ and a bottom tread ending at $q+d_i$. The tile $\rev X$ to its right has a top tread starting at $p-d_i$ and a bottom tread starting at $q$. The path $p-d_i,\,p,\,q,\,q+d_i$ joins the top curve to the bottom curve and separates the two tiles near $pq$. Tiles have horizontal extent within distance $1$ of that of their treads, and treads are longer than $10$, so there is no other contact. Edges $b_i$ are treated in the same way. So the tiles of a row have disjoint interiors, and their union is the region between the two curves.

\begin{lemma}\label{lem:stack}
Let a row have, in consecutive places, $X^{j}$ and $\rev X^{k}$ with $j\le2m$ and $k\ge2$ throughout. Put above each $X^j$ a tile $\rev X^{j'}$ and above each $\rev X^k$ a tile $X^{k''}$ (notation of Lemma~\ref{lem:exchange}). Then the bottom boundary of the new row equals the top boundary of the old row.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:exchange}, with $C_{i-1}^{j}=UBh$ and $C_i^k=hAZ$, the old top boundary is, by \eqref{eq:row}, a repetition of blocks
\[ UBh\;A\;\rev ZAh\;B . \]
The new bottom boundary is a repetition of blocks $\rev{C_{i-1}^{j'}}\,B\,C_i^{k''}\,A=hBU\;B\;hA\rev Z\;A$. Starting to read at $U$, both are the periodic word $\cdots U\,B\,h\,A\,\rev Z\,A\,h\,B\,U\cdots$. The words $U,Z$ may vary from block to block.
\end{proof}

Note the point of the lemma: the two junction letters come in the two orders $BhA$ and $AhB$. In the lower row the first letter belongs to a tile and the second to the junction, and in the upper row it is the other way round.

\smallskip\noindent\textbf{Patches.} Going up a column that starts with $X^1$, the rule of Lemma~\ref{lem:stack} gives
\[ X^1,\ \rev X^{2m},\ X^3,\ \rev X^{2m-2},\ X^5,\dots,\rev X^{2},\ X^{2m+1}, \]
and a column starting with $\rev X^{2m+1}$ runs through the same list backwards, with the other orientation: $\rev X^{2m+1},X^2,\rev X^{2m-1},\dots,X^{2m},\rev X^1$. Alternating these two kinds of columns gives a \emph{patch} with $2m+1$ rows. In each \emph{period} (two adjacent columns) every class occurs exactly twice. The excluded cases of Lemma~\ref{lem:exchange} occur only on the top and bottom boundaries of the patch.

\begin{figure}[ht]
\begin{tikzpicture}[scale=0.2,line join=round]
\draw[fill=blue!18] (0.000,0.000) -- (11.681,-1.973) -- (11.513,-0.987) -- (14.513,-0.987) -- (14.677,0.000) -- (17.677,0.000) -- (17.840,-0.987) -- (17.999,-1.974) -- (14.999,-1.974) -- (14.844,-2.962) -- (11.844,-2.962) -- (12.003,-3.949) -- (-0.323,-1.974) -- (-0.163,-0.987) -- cycle;
\node at (5.96,-2.00) {\scriptsize $1$};
\draw[fill=green!22] (17.517,0.987) -- (29.843,-0.988) -- (29.999,0.000) -- (32.999,0.000) -- (32.839,0.987) -- (35.839,0.987) -- (35.680,0.000) -- (35.517,-0.987) -- (32.517,-0.987) -- (32.684,-1.973) -- (29.684,-1.973) -- (29.521,-2.959) -- (17.840,-0.987) -- (17.677,0.000) -- cycle;
\node at (23.67,-0.98) {\scriptsize \rotatebox{180}{$3$}};
\draw[fill=blue!18] (36.003,1.974) -- (47.683,0.001) -- (47.516,0.987) -- (50.516,0.987) -- (50.679,1.974) -- (53.679,1.974) -- (53.843,0.987) -- (54.002,0.000) -- (51.002,-0.000) -- (50.847,-0.988) -- (47.847,-0.988) -- (48.006,-1.975) -- (35.680,0.000) -- (35.839,0.987) -- cycle;
\node at (41.96,-0.03) {\scriptsize $1$};
\draw[fill=green!22] (53.520,2.961) -- (65.846,0.986) -- (66.001,1.974) -- (69.001,1.974) -- (68.842,2.961) -- (71.842,2.961) -- (71.683,1.974) -- (71.519,0.987) -- (68.519,0.987) -- (68.687,0.001) -- (65.687,0.001) -- (65.523,-0.985) -- (53.843,0.987) -- (53.679,1.974) -- cycle;
\node at (59.67,1.00) {\scriptsize \rotatebox{180}{$3$}};
\draw[fill=orange!30] (-3.486,0.987) -- (-0.486,0.987) -- (-0.330,1.975) -- (11.995,0.000) -- (11.836,0.987) -- (14.836,0.987) -- (14.677,0.000) -- (14.513,-0.987) -- (11.513,-0.987) -- (11.681,-1.973) -- (0.000,0.000) -- (-0.163,-0.987) -- (-3.163,-0.987) -- (-3.327,0.000) -- cycle;
\node at (5.45,0.07) {\scriptsize \rotatebox{180}{$2$}};
\draw[fill=orange!30] (14.999,1.974) -- (17.999,1.974) -- (17.832,2.960) -- (29.513,0.987) -- (29.676,1.974) -- (32.676,1.974) -- (32.839,0.987) -- (32.999,0.000) -- (29.999,0.000) -- (29.843,-0.988) -- (17.517,0.987) -- (17.677,0.000) -- (14.677,0.000) -- (14.836,0.987) -- cycle;
\node at (24.06,0.92) {\scriptsize $2$};
\draw[fill=orange!30] (32.517,2.961) -- (35.517,2.961) -- (35.672,3.949) -- (47.998,1.974) -- (47.839,2.961) -- (50.839,2.961) -- (50.679,1.974) -- (50.516,0.987) -- (47.516,0.987) -- (47.683,0.001) -- (36.003,1.974) -- (35.839,0.987) -- (32.839,0.987) -- (32.676,1.974) -- cycle;
\node at (41.46,2.04) {\scriptsize \rotatebox{180}{$2$}};
\draw[fill=orange!30] (51.002,3.948) -- (54.002,3.948) -- (53.835,4.934) -- (65.515,2.961) -- (65.679,3.948) -- (68.679,3.948) -- (68.842,2.961) -- (69.001,1.974) -- (66.001,1.974) -- (65.846,0.986) -- (53.520,2.961) -- (53.679,1.974) -- (50.679,1.974) -- (50.839,2.961) -- cycle;
\node at (60.06,2.89) {\scriptsize $2$};
\draw[fill=green!22] (-6.004,1.974) -- (-3.004,1.974) -- (-3.171,2.960) -- (-0.171,2.960) -- (-0.008,3.946) -- (11.673,1.974) -- (11.836,0.987) -- (11.995,0.000) -- (-0.330,1.975) -- (-0.486,0.987) -- (-3.486,0.987) -- (-3.327,0.000) -- (-6.327,0.000) -- (-6.167,0.987) -- cycle;
\node at (5.84,1.97) {\scriptsize $3$};
\draw[fill=blue!18] (11.513,2.961) -- (14.513,2.961) -- (14.669,3.949) -- (17.669,3.949) -- (17.510,4.936) -- (29.835,2.961) -- (29.676,1.974) -- (29.513,0.987) -- (17.832,2.960) -- (17.999,1.974) -- (14.999,1.974) -- (14.836,0.987) -- (11.836,0.987) -- (11.673,1.974) -- cycle;
\node at (23.56,2.99) {\scriptsize \rotatebox{180}{$1$}};
\draw[fill=green!22] (29.999,3.948) -- (32.999,3.948) -- (32.831,4.934) -- (35.831,4.934) -- (35.995,5.920) -- (47.675,3.948) -- (47.839,2.961) -- (47.998,1.974) -- (35.672,3.949) -- (35.517,2.961) -- (32.517,2.961) -- (32.676,1.974) -- (29.676,1.974) -- (29.835,2.961) -- cycle;
\node at (41.84,3.94) {\scriptsize $3$};
\draw[fill=blue!18] (47.516,4.935) -- (50.516,4.935) -- (50.671,5.923) -- (53.671,5.923) -- (53.512,6.910) -- (65.838,4.935) -- (65.679,3.948) -- (65.515,2.961) -- (53.835,4.934) -- (54.002,3.948) -- (51.002,3.948) -- (50.839,2.961) -- (47.839,2.961) -- (47.675,3.948) -- cycle;
\node at (59.56,4.96) {\scriptsize \rotatebox{180}{$1$}};
\end{tikzpicture}
\caption{Two periods of a patch for $m=1$. Numbers are classes; an upside-down number marks a tile turned through $180^\circ$.}
\end{figure}

\smallskip\noindent\textbf{Stacking patches.} Write $P=P_i$, $P'=P_{i-1}$ and
\[ G=B(hA^-hB)^m,\qquad H=A(hB^+hA)^m . \]
By \eqref{eq:row}, reading periodically, the top boundary of a patch is $\cdots P\,G\,P'\,H\cdots$ and the bottom boundary is $\cdots P\,H\,P'\,G\cdots$. Place a second patch on the first so that a copy of $H$ in its bottom boundary lies on a copy of $H$ in the top boundary. Now move the second patch by $v=(-1,1)$. (The first move is unique up to multiples of the period vector.) This opens a gap between the patches. Let $w=P'-P$. As $R_{i-1}-L_{i-1}=R_i-L_i+a_i+b_i-c_i-d_i$,
\[ w=(a_i+b_i)-(c_i+d_i)+O(m\beta), \]
so $w$ is horizontal up to $O(m\beta)$ and its horizontal part lies in $[-0.73,-0.67]$. After $H$ the lower curve reads $P\,G\,P'$ and the upper one, which starts at distance $v$ from it, reads $P'\,G\,P$. Then both read $H$ again.

\begin{lemma}\label{lem:band}
In each period the gap consists of four polygons with disjoint interiors: the band $\{x+\tau v:x\in H,\,0\le\tau\le1\}$, the quadrilateral with sides $P,\,w+v,\,P',\,v$, the band $\{x+\tau(w+v):x\in G,\,0\le\tau\le1\}$, and a second quadrilateral with sides $P',\,v,\,P,\,w+v$.
\end{lemma}
\begin{proof}
The edges of $G$ and $H$ have directions between $0$ and $\frac\pi2+0.18$, so the vector between any two points of $G$, or of $H$, has a direction in this range or the opposite one. The vectors $v$ and $w+v\approx(-1.7,1)$ have directions $135^\circ$ and about $150^\circ$, outside it. So $H$ is disjoint from $H+\tau v$ and $G$ from $G+\tau(w+v)$ for $0<\tau\le1$, and the bands are polygons. After $H$ the lower curve is at a point $o$ and the upper at $o+v$; after $P$ and $P'$ they are at $o+P$ and $o+P'+v=o+P+(w+v)$; after $G$ both have moved by the same vector; and after $P'$ and $P$ they differ by $v$ again. The two quadrilaterals are convex, since $P,P'$ are horizontal up to slope $O(m/D)$ and $v,w+v$ point up and left. Consecutive polygons share exactly a segment $v$ or $w+v$ and lie on different sides of it. Polygons that are not consecutive are at a horizontal distance of at least $1$.
\end{proof}

For each $i$, stack $m^2$ patches with $R$ periods each, and fill the gaps with bands and quadrilaterals. Since every class occurs twice in each period of a patch, this uses $M:=2m^2R$ tiles of each class.

\section{Placing the slices in the polygon}\label{sec:placing}

By the count just made, each index $i$ needs $M$ tiles $X_i^j$ of each class $j$, that is $M(2m+1)=N/2$ in all.

Divide $\partial P$ into $N$ arcs $J_1,\dots,J_N$ of $t$ sides each, plus fewer than $2N$ remaining sides. To every odd-numbered arc attach the region $E$ between a left chain and a right chain, bounded above and below by $C_0^j$ and $C_{t/2}^j$, with the left chain on the arc. Use each class $j$ for $M$ of these $N/2$ regions.

\begin{lemma}\label{lem:fit}
For large $n$ these $N/2$ regions lie in $P$, are pairwise disjoint and miss the even-numbered arcs and the central square of side $n/10$.
\end{lemma}
\begin{proof}
Since all $R_i-L_i$ are horizontal, every point of such a region has the form $x+uh_J+y$, where $x$ lies on the arc $J$, $0\le u\le1.1D$, $h_J$ is the unit vector of the direction of the treads and $|y|\le4m+4$. The angle between $h_J$ and the inner normal at points of $J$ is between $0.1$ and $0.3$. As $1.1D<0.003n$, while the circumradius is about $0.159n$ and the central square lies within $0.071n$ of the centre, the region stays in $P$ and misses the central square. On a circle, rays leaving at a fixed angle to the normal are disjoint up to the depth used here, and points at the same radius keep the angular distance of their starting points. Replacing the rotating direction by the constant $h_J$ on an arc changes positions by at most $1.1D\cdot2\pi/N$, which is less than $n/(4m^2N)$, and the terms $|y|$ and the difference between $P$ and a circle are $O(m)$. The arcs used are separated by even-numbered arcs of length $t\ge n/N-2$. So the regions are disjoint for large $n$.
\end{proof}

Cut each region into its $t/2$ slices. This gives $\frac N2\cdot\frac t2\le\frac n4$ pieces, the \emph{tiles}.

\smallskip\noindent\textbf{The core.} The rest $K$ of $P$ is bounded by $N/2$ copies of the right chain, along which $K$ is concave, by the $N/2$ even-numbered arcs, and by $O_m(1)$ further sides. (The cuts $C_0^j,C_{t/2}^j$ have $4m+1$ sides each.) 

\begin{lemma}\label{lem:core}
$K$ can be cut into $O_m(1)$ pieces that reassemble into polygons with $O_m(1)$ sides altogether, one of which is the central square.
\end{lemma}
\begin{proof}
For an even-numbered arc $J$, the \emph{cap} is the region between $J$ and its chord. It lies within an angle $\pi/N$ of the sides at its ends. The regions attached to the neighbouring arcs leave those ends along treads, which make an angle of at least $1$ with the boundary and are longer than $10$, with rises of height $1$. So for large $n$ the caps do not meet the regions.

Consider the region $E$ on an odd-numbered arc in the frame of Section~\ref{sec:slices}. Its right chain $S$ runs from $R_0$ to $R_{t/2}$ and bulges to the right of its chord, by less than $t^2\beta<D/10$. Let $\Pi$ be the parallelogram with vertices $R_0,\,R_0+(\frac D{10},0),\,R_{t/2}+(\frac D{10},0),\,R_{t/2}$, and let $K_J$ be the part of $\Pi$ to the right of $S$. The proof of Lemma~\ref{lem:fit} applies to $E\cup K_J$, with $1.2D$ in place of $1.1D$. So the polygons $K_J$ lie in $K$, and they are disjoint from each other, from the other regions, from the caps and from the central square.

The rest of $\Pi$ is the region between $S$ and its chord. It is congruent to a cap by a rotation and a translation, because $S$ is congruent to an arc of $\partial P$ with $t$ sides, and the region between such an arc and its chord is symmetric. As there are $N/2$ caps and $N/2$ polygons $K_J$, we can pair them so that each pair forms a copy of $\Pi$.

What remains of $K$ after removing the caps, the $K_J$ and the central square is bounded by the $N/2$ chords, three sides of each $K_J$, the $N$ cuts $C_0^j,C_{t/2}^j$, fewer than $2N$ sides of $P$ and the central square. So it has at most $O(mN)=O_m(1)$ sides, and it can be cut into $O_m(1)$ triangles.
\end{proof}

So the sides of $P$ on even-numbered arcs are matched with the right chains, and those on odd-numbered arcs are sides of tiles.

\smallskip\noindent\textbf{Cutting out the bands.} There are at most $m^2R$ periods with gaps for each $i$, so at most $\frac t2m^2R$ in all. As the tiles number $\frac t2\cdot2m^2R(2m+1)\le\frac n4$, this is at most $\frac n{16m}$. Each period needs two bands and two quadrilaterals. We cut each from its own rectangle in the central square. For a band $\{x+\tau u:x\in G\}$ take a rectangle containing it, of size at most $(D/3)\times(2m+8)$. Extend $G$ by horizontal segments to a curve $\kappa$ across the rectangle, and extend $G+u$ in the same way. Cut along both curves and along the two short sides of the band. The part below $\kappa$ and the part above the other curve, moved by $-u$, fit together along $G$ to a polygon with $O(1)$ sides. The same holds for $H$. So a band costs $O(1)$ pieces and leaves polygons with $O(1)$ sides, although the band itself has about $8m$ sides. For the quadrilaterals use rectangles of size at most $D\times3$, with long side parallel to $P$. The total area used is at most $\frac n{16m}\bigl(\frac{2D}3(2m+8)+6D\bigr)\le\frac{nD}{2}\le\frac{n^2}{800}$, an eighth of the area $n^2/100$ of the central square. We take these rectangles from one half of the central square and reserve the other half. The unused part of the first half has $O_m(1)$ sides.

\section{Collecting everything in the square}\label{sec:collecting}

\smallskip\noindent\textbf{Trimming.} Fix $i$. The top boundary of a row repeats (up to the order of the letters within a period) with the period vector $\tau_i=(R_{i-1}-L_{i-1})+(R_i-L_i)-d_i-a_i$. By \eqref{eq:t} its length is $2D(1+\varepsilon)$ with $|\varepsilon|\le0.4/m^3$ (and it is horizontal up to a vertical part less than $2$) for large $n$, so $\ell/|\tau_i|$ differs from $\ell/2D\approx14.1m^2$ by at most $6/m\le3$. Shifts between consecutive rows are at most $|h|+3$ horizontally, so they add up to at most $D$ within a patch. The patches can be aligned so that the total drift is at most one period (we may move a patch by multiples of $\tau_i$). Since $R\ge\ell/2D+10$, the whole stack meets a strip of width $\ell$ perpendicular to $\tau_i$ in full rows. Cut the stack along two lines perpendicular to $\tau_i$ at distance $\ell$, and along two lines parallel to $\tau_i$, as close as possible to the top and bottom boundary. This leaves a rectangle $Q_i$ of width exactly $\ell$, composed of tiles, bands and quadrilaterals or parts of them.

\begin{lemma}\label{lem:trim}
The four cuts increase the number of pieces by $O(m^2R)$, and all pieces and parts of pieces outside $Q_i$ have $O(m^2R+m^4)=O(m^2R)$ sides altogether.
\end{lemma}
\begin{proof}
$\tau_i$ has slope $O(1/D)$. So a line perpendicular to it is vertical up to an error that tends to $0$ over the height of the stack, which does not depend on $n$. It meets at most one rise, or one junction, of each boundary curve of a row, and so it meets $O(1)$ tiles per row, each in $O(1)$ segments. There are $m^2(2m+1)$ rows and fewer than $m^2$ gaps, so this gives $O(m^3)$ new pieces. Next, over a period a row boundary consists of $4m$ horizontal treads, $4m+2$ unit rises and two treads $P,P'$ with vertical part at most $2m$. So it deviates from a line parallel to $\tau_i$ by $O(m)$. The part of a row between two points at horizontal distance at least $10$ contains whole tiles, whose thickness is at least $1.9$ away from the rises, so a horizontal line stays within $O(m)$ rows over a period. So the other two lines meet $O(m)$ tiles per period, each in $O(m)$ segments: $O(m^2R)$ new pieces. Outside $Q_i$ there are $O(m)$ tiles per period at the top and bottom and $O(1)$ periods at each end of each row, with $O(m)$ sides per tile. This gives $O(m^2R)+O(m^3\cdot m)$ sides. Finally $R\ge10m^2$.
\end{proof}

Summed over the $t/2$ indices $i$, the new pieces and the sides outside the $Q_i$ number $O(\frac t2m^2R)=O(n/m)$, because $\frac t2\cdot2m^2R(2m+1)\le\frac n4$. The constants in $O(\cdot)$ are absolute.

\begin{lemma}\label{lem:collect}
For every integer $q\ge1$ there is a constant $C(q)$ with the following property. Let $T$ be a triangle with longest side $x\le2\ell$ and height $2y$ on it. From $T$ and a rectangle $\ell\times(y/q)$ one can make a rectangle of width $\ell$ with $C(q)$ pieces, even if the given rectangle comes in six parts of width $\ell/6$.
\end{lemma}
\begin{proof}
The perpendicular from the apex of $T$ meets the longest side. Cut $T$ at half its height, and cut the small triangle at the top along this perpendicular. Half-turns of the two small parts turn $T$ into an $x\times y$ rectangle, so three pieces suffice. Cut the rectangle into $q$ rectangles $x\times(y/q)$, and put these and the given rectangle side by side. The result is a rectangle of height $H=y/q$ and width between $\ell$ and $(2q+1)\ell$, made of a number of pieces bounded in terms of $q$.

Cut off rectangles $\ell\times H$ from it until the width $W$ of the rest satisfies $\ell<W\le2\ell$. It remains to turn a $W\times H$ rectangle into one of width $\ell$. Place it as $[0,W]\times[0,H]$ and put $H'=WH/\ell\le2H$. The line through $(0,H')$ and $(W,0)$ passes through $(W-\ell,H)$ and $(\ell,H'-H)$. Cut off the triangle with vertices $(W,0),(W,H),(W-\ell,H)$ and move it by $(\ell-W,H'-H)$. Cut off the triangle with vertices $(\ell,0),(W,0),(\ell,H'-H)$ and move it by $(-\ell,H)$. The three pieces form $[0,\ell]\times[0,H']$. This is the classical slide. All cuts are straight and their number is bounded in terms of $q$, so the total number of pieces is too.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The rectangles $Q_i$ all have width $\ell$; stack them. Besides them we have: the parts trimmed off, with $O(n/m)$ sides; the remains of the rectangles from which bands and quadrilaterals were cut, with $O_m(1)+O(n/m)$ sides, all but $O_m(1)$ of them on polygons lying in strips of width $O(m)$; and the polygons from the core, with $O_m(1)$ sides. Outside the reserved half of the central square, cut all these into triangles. Their sides are at most $2\ell$, as $P$ has diameter less than $0.32n$. This gives at most $C''n/m$ triangles of the first two kinds and $C''_m$ of the third.

A tile lies in a strip of width $O(m)$, since its long edges are horizontal up to $O(m)$. So do the polygons left over from the rectangles for the bands and quadrilaterals. The height of a triangle on its longest side is at most the width of any strip containing it. So triangles of the first two kinds have height $O(m)$. So the heights of the first two kinds add up to at most $C'''n$ with $C'''$ absolute. Apply Lemma~\ref{lem:collect} with a fixed absolute $q$ for them, and with $q=q_m$ depending on $m$ for the third kind, whose heights are $O(n)$. If $q$ and $q_m$ are large enough, the rectangles $\ell\times(y/q)$ needed have total height at most $n/100$, so total area at most $0.003n^2$. We cut them, each in six parts of width $\ell/6<0.05n$, from a rectangle $\frac\ell6\times\frac n{10}$ in the reserved half, by lines parallel to its short side; the length needed is at most $6\cdot n/100$. What is left of this rectangle becomes a rectangle of width $\ell$ when cut into six equal parts. The rest of the reserved half is one more rectangle and is treated with the third kind.

All pieces now form rectangles of width $\ell$. Stacked, they form a rectangle of width $\ell$ and area $\ell^2$, that is, the square. It remains to count the pieces. There are at most $\frac n4$ tiles. The trimming cuts add $O(\frac nm)$ pieces by Lemma~\ref{lem:trim}, and the bands and quadrilaterals are $O(\frac nm)$ in number. The $O(\frac nm)+O_m(1)$ triangles are cut from polygons made of $O(1)$ pieces each, apart from $O_m(1)$ exceptions, and by Lemma~\ref{lem:collect} each costs $O(1)$ or $O_m(1)$ pieces according to its kind. The total is at most $\frac n4+O(\frac nm)+O_m(1)$.
\end{proof}

\begin{remark}
All motions used are translations and rotations, so pieces need not be turned over.
\end{remark}

\section{Computer checks}\label{sec:checks}
Four Python scripts accompany this paper. They work in floating point, and polygons are shrunk by $10^{-6}$ before overlaps are tested. They test samples of parameters, and the proof does not use them.
\begin{itemize}
\item \texttt{check\_construction.py} (Lemmas~\ref{lem:slices}--\ref{lem:stack}). For $m=3$ and several $\beta$ and $i$, the slices of every class are simple and disjoint, and patches of $56$ tiles have no overlaps and no holes.
\item \texttt{check\_stack.py} (Lemmas~\ref{lem:band} and~\ref{lem:trim}). This builds the complete stack for one index $i$ with the parameters of the proof, fills the gaps, trims it to $Q_i$, and counts. The pieces cover $Q_i$ up to a relative error below $10^{-12}$. For $m=2,3$ overlaps were tested as well, and there are none. The counts are in Table~\ref{tab:counts}.
\item \texttt{check\_regions.py} (Lemma~\ref{lem:fit}). For $m=2$ and $n=5\cdot10^6$, twelve consecutive regions placed in the $n$-gon are disjoint, lie inside it and miss the central square.
\item \texttt{check\_core.py} (Lemmas~\ref{lem:fit}, \ref{lem:core} and~\ref{lem:collect}). For $m=2$ and $n=128000,\,256000$, all $2680$ regions, caps and polygons $K_J$ were placed in the $n$-gon. They are disjoint, the caps fit the hollows, and the rest is one polygon with a hole that has $55953$ and $55312$ sides, so the number does not grow with $n$. The construction in Lemma~\ref{lem:collect} was carried out for $1500$ random triangles with $q\in\{1,2,5\}$.
\end{itemize}
\begin{table}[ht]
\begin{tabular}{ccccccc}
$m$ & $n$ & $i$ & tiles & new & filler & sides\\\hline
$2$ & $5\cdot10^6$ & $466$ & $2680$ & $0.42$ & $0.25$ & $6.7$\\
$3$ & $4\cdot10^7$ & $579$ & $17262$ & $0.21$ & $0.23$ & $4.2$\\
$4$ & $10^8$ & $367$ & $67968$ & $0.12$ & $0.20$ & $3.1$\\
$5$ & $2\cdot10^8$ & $250$ & $199650$ & $0.08$ & $0.17$ & $2.4$
\end{tabular}
\medskip
\caption{Counts for one stack. ``New'' is the number of extra pieces made from tiles by the four trimming cuts, ``filler'' the number of band and quadrilateral pieces in $Q_i$, and ``sides'' the number of sides of the tile parts outside $Q_i$, each divided by the number of tiles. The proof needs all three to be $O(1/m)$.}\label{tab:counts}
\end{table}

\emph{What was not checked by computer.} The scripts do not cut the bands out of the central square, they do not test the area and height estimates in Sections~\ref{sec:placing} and~\ref{sec:collecting}, and they do not carry out the final assembly in the proof of Theorem~\ref{thm:main}. No complete dissection was built for any $n$.

\section*{AI statement}
The author wrote this paper with the help of Claude (Anthropic), which generated the proof, programs and text.

\end{document}